\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[margin=24mm]{geometry}
\usepackage{caption,fancyhdr}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A New Proof of Sendov's Conjecture by Mathematical Induction},pdfauthor={Senjian An},pdfsubject={Scalar induction, affine degree descent, and exact polynomial certification}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Fraw}{\widetilde F}
\newcommand{\Am}{\mathcal A_m}
\newcommand{\Dp}{\mathcal D}
\newcommand{\CompanionVersion}{1.1.0}
\newcommand{\CompanionDate}{1 December 2026}
\newcommand{\CompanionURL}{https://doi.org/10.5281/zenodo.24692310}
\newcommand{\VerifierSHA}{7397d665d2cfb92a84e4c7673a221c83e39a8bd19fb6433d40bc519f3ad8339f}
\newcommand{\CertificateSHA}{83d959a3f61209aaceb01a948942c5e6b048d0ca2358f88c18f857d2ed499b31}

\title{A New Proof of Sendov's Conjecture\\by Mathematical Induction}
\author{Senjian An\\[3pt]
\small School of Electrical Engineering, Computing and Mathematical Sciences\\
\small Curtin University, Perth, Australia\\
\small\texttt{s.an@curtin.edu.au}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give an alternative proof of Sendov's conjecture by mathematical
induction on the maxima of a rational scalar majorant arising from
the Mazur--Tao reduction. The majorant bounds the raw origin
obstruction. Numerical landscapes motivate the construction,
but the degree step is established by the exact directional inequality
$mV_m+(\alpha+2/5)V_\alpha<0$. It transports a maximizer backwards
along an affine path and proves that the feasible-slice maximum
$M_V(m)$ is strictly decreasing for every real $m\ge6$, without
assuming a unique or smooth optimizing branch. A short positive
decomposition of a quintic gives the base estimate $M_V(6)<4/5$.
The resulting uniform bound contradicts the raw polynomial
obstruction; classical low-degree results complete the theorem.
We also prove $M_V(m)\to1/4$ and a direct pointwise degree derivative
for $m\ge64$. The transport sign uses an exact finite Bernstein
certificate with 4186 positive rational coefficients. Thus the
contribution is an induction-based completion with a geometric
explanation and reproducible exact certification; the proof retains
computer assistance at this one sign lemma.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Let $P$ be a complex polynomial of degree $n\ge2$ whose zeros lie in
the closed unit disk. Sendov's conjecture asserts that, for every zero
$a$ of $P$, some zero $\xi$ of $P'$ satisfies $|a-\xi|\le1$.
The constant one is sharp, as the example $P(z)=z^n-1$ shows.
The survey of Sendov~\cite{sendov2002} and the monograph of Rahman and
Schmeisser~\cite{rahmanschmeisser2002} place the problem within the
geometry of polynomial zeros and critical points; the work of Phelps
and Rodriguez~\cite{phelpsrodriguez1972} concerns its extremal structure.

The low-degree cases were developed over several decades. Brannan
treated cubics~\cite{brannan1968}, Rubinstein treated cubics and
quartics~\cite{rubinstein1968}, and Meir and Sharma treated
quintics~\cite{meirsharma1969}. Borcea proved results for polynomials
with at most six and at most seven distinct zeros
\cite{borcea1996a,borcea1996b}; Brown gave another degree-seven
proof~\cite{brown1997}. Brown and Xiang established the conjecture
for degree at most eight, and more generally for polynomials with
at most eight distinct zeros~\cite{brownxiang1999}. In the
high-degree direction, D\'egot proved a threshold result depending
on the distinguished zero~\cite{degot2014}, while Tao obtained an
absolute sufficiently-large-degree theorem~\cite{tao2022}.

Mazur's recent computer-assisted proof~\cite{mazur2026}, subsequently
digested and streamlined by Tao~\cite{tao2026}, resolves the all-degree
problem through inequalities for a small number of scalar parameters.
Zhang~\cite{zhang2026} has since given an analytic completion of
Tao's framework using a $D$-companion-matrix formulation and separate
small- and large-parameter estimates. Companion-matrix methods have
a broader history in this area~\cite{cheungng2006}, and related
critical-point inequalities are studied by Tang and
Zhang~\cite{tangzhang2025}. These developments provide the setting
for the present paper: our purpose is an alternative completion
based on mathematical induction in the degree parameter.

Why might induction help? The conclusion concerns every polynomial
of degree $n$, but removing one zero does not directly transfer its
critical points to those of a polynomial of degree $n-1$. If
$P(z)=(z-b)R(z)$, then $P'(z)=(z-b)R'(z)+R(z)$; knowledge of the
zeros of $R'$ alone does not determine those of $P'$. The scalar
reduction changes the comparison problem. It becomes possible to
transport a point in a low-dimensional parameter domain between
degrees, while controlling the value of a scalar obstruction.

The author's earlier scalar proof~\cite{anv1} and September
hand-checkable distillation~\cite{anhand2026} used envelopes and
separate inequalities to control the unbounded degree range. The
subsequent geometric study~\cite{angeometry2026} investigated the
shape of a substituted bound and constructed additional analytic
majorants. The present work starts one step earlier in the origin
inequality and retains the geometric defect $Q=1-c^2/d$. This gives
an original raw profile $\Fraw$ and an integral-free rational
majorant $V$. These are the two profiles studied below; the refined
profile $H_m$ in the preceding geometric paper is a different upper
function and is not plotted here.

\paragraph{The new degree comparison.}
Write $m=n-1$ and let $M_V(m)$ be the maximum of $V(m,\alpha)$ over
its geometric feasible slice. The numerical landscape suggests that
these maxima decrease with $m$. We prove the stronger real-parameter
statement
\[
 M_V(m_2)<M_V(m_1)\qquad(6\le m_1<m_2)
\]
from the directional inequality
\[
 mV_m+(\alpha+2/5)V_\alpha<0.
\]
The associated comparison paths are exactly affine:
$\alpha+2/5=\lambda m$. Tracing a later maximizer backwards along
such a path proves the maximum comparison without requiring a unique
or smooth optimizing branch. An elementary base estimate
$M_V(6)<4/5$ then propagates by mathematical induction. The original
polynomial obstruction would require
$1<\Fraw\le V<4/5$, a contradiction. Classical results close the
remaining polynomial degrees $n\le6$.

\paragraph{Scope and verification.}
The induction is carried out on the maximum of a rational scalar
majorant arising from the polynomial reduction. Its hypothesis is
$M_V(m)<4/5$, and the inductive bound excludes a counterexample in
each successive degree. The comparison takes place in the scalar
parameter domain; the polynomial application uses the forward
reduction from a counterexample to an admissible scalar pair.
The comparison with the integral, the base estimate, and the
transport-of-maxima argument are elementary analytic proofs. The
directional sign is proved by an exact finite polynomial certificate
with 4186 positive rational Bernstein coefficients. Thus this is a
computer-assisted induction proof. Its contribution is the continuous
degree descent of a global scalar maximum, proved by affine transport
and a separation of values at the feasibility boundary.

\paragraph{Organization.}
Section~\ref{sec:landscape} presents the numerical motivation before
the detailed proof. Section~\ref{sec:scalar-setup} connects the raw
profile to the polynomial problem and states the main theorem.
Section~\ref{sec:majorization} eliminates the integral.
Sections~\ref{sec:induction} and \ref{sec:base} give the induction
step and base case, and Section~\ref{sec:certificate} proves the
directional sign. Section~\ref{sec:discussion} discusses the limit,
the geometric content, and reproducibility. The appendices provide
the cubic envelope, the underlying polynomial reduction, the origin
limit, and an elementary large-degree derivative estimate.

\section{The decreasing scalar landscape}\label{sec:landscape}

The relevant geometry is visible before the full algebra is developed.
The degree parameter is $m=n-1$, and
$\alpha=m(1-|a|^2)/2$ records the radial position of the distinguished
zero on the degree-dependent scale. After a polar envelope eliminates
the third parameter $\eta$, the raw obstruction becomes
$\Fraw(m,\alpha)$. Replacing its integral by an upper estimate gives
$V(m,\alpha)$. Their exact definitions and common feasible slice
$\mathcal A_m$ appear in Section~\ref{sec:scalar-setup}.

We maximize each profile independently:
\[
 M_{\rm raw}(m)=\max_{\alpha\in\mathcal A_m}\Fraw(m,\alpha),
 \qquad M_V(m)=\max_{\alpha\in\mathcal A_m}V(m,\alpha).
\]
The pointwise comparison $\Fraw\le V$ gives $M_{\rm raw}\le M_V$.
Figure~\ref{fig:maximum-bounds} shows numerical values at every integer
$m=6,\ldots,120$. Both sampled sequences decrease, and both remain
well below the contradiction threshold one. At $m=6$ the maxima
are approximately $0.531179$ and $0.792906$; at $m=120$ they are
approximately $0.259098$ and $0.406448$. The rational profile is
reoptimized at each degree: its curve is not obtained by evaluating
$V$ at the maximizing parameter of the raw profile.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\textwidth]{figures/maximum_bounds.pdf}
\caption{Numerical maximum heights of the original raw profile
$\Fraw$ (solid dark blue) and the rational majorant $V$ (dashed blue),
computed separately over the common feasible slice for integer
$6\le m\le120$. The horizontal lines show the contradiction
threshold $1$, the proved uniform ceiling $4/5$, and the common
limit $1/4$. The curves motivate the induction argument. Continuous
strict descent of $M_V$ is proved in this paper; the plotted descent
of $M_{\rm raw}$ is numerical evidence.}
\label{fig:maximum-bounds}
\end{figure}

Three features are useful for proof design. First, the slack below one
allows the integral to be relaxed while retaining a contradiction.
Second, the maximum can decrease even while its location moves to
larger $\alpha$. Third, the optimizing branch can change: in this
integer sample, the raw maximizer first selects the origin at $m=50$,
whereas the rational maximizer first reaches the cap $\alpha=17$
at $m=58$. A degree comparison must therefore account for endpoint
transitions and cannot rely on differentiating a single numerical
optimizer curve.

The level sets in Figure~\ref{fig:transport-geometry} suggest a more
stable object: a family of comparison directions. The affine paths
$\alpha+2/5=\lambda m$ follow the broad increasing ridge over the
intermediate range, but they are defined independently of that ridge.
The derivative of $V$ along each path is
\[
 \frac{d}{dm}V(m,\lambda m-2/5)
 =\frac1m\{mV_m+(\alpha+2/5)V_\alpha\}.
\]
Proving this derivative negative creates a direction of descent at
every physical point. In particular, it supplies a comparison at
every maximizing point, including a change between branches.
Joint concavity of $V$ is not required.

\begin{figure}[htbp]
\centering
\includegraphics[width=.97\textwidth]{figures/affine_transport_geometry.pdf}
\caption{Numerical level sets of the rational profile and its maximizing
parameter, together with the exact comparison paths
$\alpha+2/5=\lambda m$ for $\lambda=0.15,0.25,0.35$.
Arrows point toward larger $m$. The ridge is a numerical diagnostic;
the sign of the derivative along the affine paths is established
by the exact transport certificate. The actual maximizing parameter
is not assumed to satisfy an affine law.}
\label{fig:transport-geometry}
\end{figure}

This is the geometric motivation for mathematical induction. A
maximizer at degree $m$ is compared with a point at degree $m-1$
by moving backwards along a controlled path. The proof uses a
strict separation between the value at the origin and the value
on the positive feasibility boundary to keep this path admissible.
The figures explain why such a comparison is plausible; the
inequalities in the following sections establish it for all degrees.

\subsection*{Proof overview}

The argument has four steps. The notation and domains are specified
in Section~\ref{sec:scalar-setup}.
\begin{enumerate}
\item A hypothetical polynomial counterexample supplies an admissible
pair $(m,\alpha)$ for which the raw scalar profile satisfies
$\Fraw(m,\alpha)>1$. The cubic polar envelope transfers the actual
polynomial parameters to this profile
(Section~\ref{sec:polynomial-bridge} and Appendices~A--B).
\item An integral estimate gives $\Fraw(m,\alpha)\le V(m,\alpha)$.
The rational function $V$ retains the geometric defect $Q$ and is the
object compared between degrees (Section~\ref{sec:majorization}).
\item Affine transport proves $M_V(m_2)<M_V(m_1)$ whenever
$6\le m_1<m_2$. The transport inequality is supplied by one exact
polynomial certificate (Sections~\ref{sec:induction} and
\ref{sec:certificate}).
\item The elementary base estimate $M_V(6)<4/5$ propagates by
mathematical induction. Hence every relevant raw profile is below
$4/5$, contradicting the first step. Classical low-degree results
cover the remaining polynomial degrees (Section~\ref{sec:base}).
\end{enumerate}

The main geometric point in the third step is admissibility.
Every maximum exceeds $1/4$, as seen by evaluating at the origin,
whereas every positive physical point with $Q\le0$ has value at most $1/6$.
A backward path from a maximizer has increasing value, so it cannot
cross into that excluded region. This separation controls the
changing feasible slice even when maximizing branches meet or a
maximizer reaches a boundary.

\paragraph{Numerical method.}
The supplementary script evaluates the raw integral with Gaussian
quadrature in a form retaining its principal cancellation, and uses
the exact continuous origin values. At each degree it locates peak
candidates on a parameter grid, refines them by bounded scalar
optimization, and compares both endpoints. The two profiles are
optimized separately. Selected raw values were also checked against
direct adaptive quadrature. The sampled data and the plotting script
are supplied as numerical diagnostics; none is an input to the exact
degree-descent certificate.

\section{The scalar problem and the main theorem}\label{sec:scalar-setup}

For real $m\ge6$ and $0\le\alpha\le17$, set
\begin{equation}\label{eq:defs-envelope}
 u=\frac{\alpha}{\alpha+3},\qquad
 \eta=u-\frac{u^3}{30},\qquad
 r=\frac{\eta}{\alpha}
   =\frac{1-u^2/30}{\alpha+3},\qquad \delta=1-\eta.
\end{equation}
The displayed expression for $r$ defines its value $1/3$ at zero.
Define
\begin{equation}\label{eq:defs-geometry}
 d=1-\frac{2\alpha}{m},\qquad
 c=1-\frac{\alpha}{m}-\frac\eta2=\frac{d+\delta}{2},\qquad
 Q=1-\frac{c^2}{d},\qquad \theta=\frac Q\alpha.
\end{equation}
We first work on the physical domain
\[
 \Omega=\{(m,\alpha):m\ge6,\ 0\le\alpha\le17,\ 2\alpha<m\}.
\]
On this domain $c,d,\delta$ and $1-Q=c^2/d$ are positive. There is
no singularity at $\alpha=0$, because
\begin{equation}\label{eq:theta-stable}
 \theta=
 \frac{r-\alpha(1/m+r/2)^2}{d}
 =r-\frac{\alpha}{d}(1/m-r/2)^2,
 \qquad \theta(m,0)=\frac13.
\end{equation}
Thus the following majorant is smooth on $\Omega$, including its
one-sided boundary at zero:
\begin{equation}\label{eq:V}
 \boxed{\displaystyle
 V(m,\alpha)=
 \frac{\theta}{2(1-Q)}+\frac r4+\frac1{2m}+\frac{\theta}{4m}
 +\frac{3\theta}{4(1-Q)^2(m-2)}
 +\frac{6\theta d}{m\delta^3}.}
\end{equation}
Its origin value is
\begin{equation}\label{eq:V0}
 V(m,0)=\frac14+\frac{31}{12m}+\frac1{4(m-2)}.
\end{equation}

The geometric feasible slice is the compact set
\begin{equation}\label{eq:feasible}
 \Am=\{\alpha\in[0,17]:d-c^2\ge0\}.
\end{equation}
Indeed $d-c^2\ge0$ forces $d\ge0$; equality $d=0$ would imply
$c=0$, contradicting $c=\delta/2>0$. Hence every point of $\Am$
lies in $\Omega$. In particular, $V$ is continuous on $\Am$, and
its maximum exists. For positive feasible $\alpha$,
\begin{equation}\label{eq:Q-identity}
 Q=\eta-\frac{(\alpha/m-\eta/2)^2}{d},\qquad
 0\le Q\le\eta\le\frac{\alpha}{\alpha+3}<1.
\end{equation}

For comparison, the original raw scalar profile is
\begin{equation}\label{eq:raw}
 \Fraw(m,\alpha)=
 \frac{Q/(2m)-c+dm(m+1)J_p}{2\alpha},\qquad
 J_p=\int_0^1 t(1-2ct+dt^2)^p\,dt,\quad p=\frac{m-1}{2}.
\end{equation}
At zero its continuous extension is
\begin{equation}\label{eq:raw-origin}
 \Fraw(m,0)=\frac14+\frac7{12m}+\frac1{2(m-2)}.
\end{equation}
The raw profile precedes the refined obstruction $H_m$ in the
polynomial reduction. The endpoint transfer below explains why a
hypothetical counterexample forces this raw profile above one.

\begin{theorem}\label{thm:main}
Let $V$, $\Fraw$, and $\Am$ be as above, and put
\[
 M_V(m)=\max_{\alpha\in\Am}V(m,\alpha),\qquad
 M_{\rm raw}(m)=\max_{\alpha\in\Am}\Fraw(m,\alpha).
\]
Then for all real $6\le m_1<m_2$,
\begin{equation}\label{eq:max-descent}
 M_V(m_2)<M_V(m_1).
\end{equation}
Furthermore, for every real $m\ge6$ and $\alpha\in\Am$,
\begin{equation}\label{eq:uniform-bound}
 \Fraw(m,\alpha)\le V(m,\alpha)\le M_V(m)<\frac45,
\end{equation}
and
\begin{equation}\label{eq:limits}
 \lim_{m\to\infty}M_V(m)
 =\lim_{m\to\infty}M_{\rm raw}(m)=\frac14.
\end{equation}
The proof of \eqref{eq:max-descent} uses the exact finite certificate
in Section~\ref{sec:certificate}. Strict descent of $M_{\rm raw}$ is
not a consequence asserted by this theorem.
\end{theorem}

\subsection{The polynomial obstruction and monotone endpoint transfer}
\label{sec:polynomial-bridge}

We state precisely how the preceding scalar theorem completes Sendov's
conjecture. The required polynomial reduction is due to Mazur and Tao
\cite{mazur2026,tao2026}; Appendix~\ref{app:reduction-complete}
reproduces the needed origin inequality and the cap $\alpha\le17$.

Suppose an interior zero $a\in(0,1)$ of a polynomial of degree
$n=m+1$ has all critical points at distance at least one. Put
\[
 q_j=(a-\xi_j)^{-1},\qquad
 x=\operatorname{Re}\left(\frac1m\sum_{j=1}^m q_j\right),\qquad
 \alpha=\frac m2(1-a^2),\qquad \eta_0=1-2ax+a^2.
\]
The reduction gives $0<\alpha<m/2$, $\alpha\le17$, $0<\eta_0<1$,
the polar inequality
\[
 I(\alpha,\eta_0)=\int_0^1
 e^{\alpha[-1+(2-\eta_0)t]}\,dt>1,
\]
and the raw origin inequality
\begin{equation}\label{eq:polynomial-raw}
 2\alpha+ax\le\frac{1-x^2}{2m}
 +a^2m(m+1)\int_0^1t(1-2axt+a^2t^2)^{(m-1)/2}\,dt.
\end{equation}
The cubic-envelope theorem, reproduced in
Appendix~\ref{sec:verified-envelope}, gives
$\eta_0<\eta_{\rm c}(\alpha)=u-u^3/30$.

It is important to transfer the \emph{raw} inequality before making
the rational relaxation. At fixed $m,\alpha$, keep $d=1-2\alpha/m$
and let $\eta$ vary over $[\eta_0,\eta_{\rm c}(\alpha)]$. Define
\[
 c(\eta)=1-\frac\alpha m-\frac\eta2,\quad
 Q(\eta)=1-\frac{c(\eta)^2}{d},\quad
 B_\eta(t)=1-2c(\eta)t+dt^2,
\]
\begin{equation}\label{eq:Phi}
 \Phi(m,\alpha,\eta)=
 \frac{Q(\eta)/(2m)-c(\eta)
 +dm(m+1)\int_0^1tB_\eta(t)^p\,dt}{2\alpha},
 \qquad p=\frac{m-1}{2}.
\end{equation}
At the actual endpoint, $d=a^2$, $c(\eta_0)=ax$, and
$Q(\eta_0)=1-x^2\ge0$. Thus \eqref{eq:polynomial-raw} is precisely
$1\le\Phi(m,\alpha,\eta_0)$.

Throughout the endpoint interval,
$c(\eta)=(d+1-\eta)/2>0$, and
\[
 Q'(\eta)=\frac{c(\eta)}d>0,\qquad
 \partial_\eta B_\eta(t)=t.
\]
Consequently $Q(\eta)\ge0$, so the cubic substituted point belongs
to $\mathcal A_m$, and the kernel is nonnegative. Direct
differentiation yields
\begin{equation}\label{eq:Phi-monotone}
 \partial_\eta\Phi
 =\frac1{2\alpha}\left[
 \frac{c(\eta)}{2md}+\frac12+
 dm(m+1)p\int_0^1t^2B_\eta(t)^{p-1}\,dt\right]>0.
\end{equation}
We therefore obtain the full implication
\begin{equation}\label{eq:sendov-contradiction}
 1\le\Phi(m,\alpha,\eta_0)
 <\Phi(m,\alpha,\eta_{\rm c}(\alpha))
 =\Fraw(m,\alpha)\le V(m,\alpha)<\frac45
\end{equation}
whenever $m\ge6$. This contradiction excludes every such interior
configuration in polynomial degrees $n\ge7$.

\begin{corollary}[Sendov's theorem]\label{cor:sendov}
Let $P$ be a complex polynomial of degree $n\ge2$, with all zeros
in the closed unit disk. For each zero $a$ of $P$, there is a zero
$\xi$ of $P'$ with $|a-\xi|\le1$.
\end{corollary}

\begin{proof}
The degrees $2\le n\le6$ follow, for example, from the theorem of
Brown and Xiang for $n\le8$~\cite{brownxiang1999}. Suppose $n\ge7$
and a strict counterexample exists. Let $R>1$ be the minimum
critical distance at its distinguished zero. Replacing $P(z)$ by
$R^{-n}P(Rz)$ puts that zero strictly inside the unit disk and makes
all its critical distances at least one. Rotation makes the zero
real and nonnegative. A multiple distinguished zero is already
critical. The zero $a=0$ is excluded by the product identity in
Appendix~\ref{app:reduction-complete}. For $0<a<1$,
\eqref{eq:sendov-contradiction}, based on Theorem~\ref{thm:main},
gives the contradiction.
\end{proof}

Thus the new induction operates on the stronger scalar invariant.
The polynomial reduction, the endpoint transfer, and the classical
low-degree theorem are explicit ingredients in its application to
Sendov's statement.

\section{Why the rational function bounds the raw profile}
\label{sec:majorization}

We adapt the weighted-kernel estimates of Zhang~\cite{zhang2026}
and retain the fourth-power split developed in the preceding geometric
study~\cite{angeometry2026}. The complete argument is given here
to establish $\Fraw\le V$ directly.
Fix positive feasible $\alpha$. Put
\[
 q=p-1=\frac{m-3}{2},\qquad
 B(t)=1-2ct+dt^2,
 \qquad A(t)=(1-ct)^2.
\]
Since $0<d,\delta\le1$, we have $0<c=(d+\delta)/2\le1$.
Moreover, on $0\le t\le1$,
\[
 B=A+dQt^2\ge A\ge0,\qquad
 1-B=t[\delta+d(1-t)]\ge0,
\]
so $0\le B(t)\le1$. Since $p\ge2$, the function
$x\mapsto x^{p-1}$ is convex on the nonnegative half-line, and
trapezoidal integration gives
\begin{equation}\label{eq:trapezoid}
 B^p-A^p\le\frac{pdQt^2}{2}(A^q+B^q).
\end{equation}

\subsection{The principal term and the fourth-power remainder}

The principal integral is exact:
\[
 J_A=\int_0^1t(1-ct)^{m-1}\,dt
 =\frac{1-(1-c)^m(1+mc)}{c^2m(m+1)}.
\]
The principal remainder can be extended to its zero at $1/c$:
\[
 I_{\rm pr}=\int_0^1t^3(1-ct)^{m-3}\,dt
 \le\frac{6}{c^4(m-2)(m-1)m(m+1)}.
\]
Define
\[
 I_B=\int_0^1t^3B(t)^q\,dt,\quad
 K=\frac{d^2m(m^2-1)\theta}{4},\quad
 E=\frac{\theta}{2(1-Q)}+\frac r4+\frac1{2m}+\frac\theta{4m}.
\]
Integrating \eqref{eq:trapezoid}, substituting in \eqref{eq:raw}, and
discarding the nonpositive endpoint term from $J_A$ yields
\begin{equation}\label{eq:raw-pre-W}
 \Fraw\le E+
 \frac{3\theta}{4(1-Q)^2(m-2)}+\frac12K I_B.
\end{equation}
Here we used the exact identity
\[
 \frac{Q/(2m)-c+d/c^2}{2\alpha}=E.
\]

For completeness, put $y=d/(2\delta)$, $w=\delta+d/2$, and
\[
 M_{q,4}=\left(\frac{q}{q+4}\right)^q
              \left(\frac4{q+4}\right)^4.
\]
Here $0<w\le3/2<2$, so $1/w>1/2$. On $0\le t\le1/2$,
$B(t)\le1-wt$. Extending the resulting beta integral to $1/w$
bounds this part by
\[
 \frac{96}{(m^2-1)(m+3)(m+5)w^4}.
\]
On $1/2\le t\le1$, use
\[
 B(t)^q[1-B(t)]^4\le M_{q,4},\qquad
 1-B(t)=t[\delta+d(1-t)],\qquad
 \frac1t\le1+2(1-t).
\]
The remaining elementary integral is
\[
 \int_{1/2}^1\frac{1+2(1-t)}{[\delta+d(1-t)]^4}\,dt
 =\frac{9+7y+2y^2}{12\delta^4(1+y)^3}.
\]
Combining the two pieces proves
\begin{equation}\label{eq:I-four}
 I_B\le
 \frac{96}{(m^2-1)(m+3)(m+5)w^4}
 +M_{q,4}\frac{9+7y+2y^2}{12\delta^4(1+y)^3}.
\end{equation}

\subsection{A rational bound for the weighted remainder}

The scalar coefficient admits the elementary bound
\begin{equation}\label{eq:coefficient19}
 \frac{m(m^2-1)}4M_{q,4}<\frac{19}{m}.
\end{equation}
Indeed, with $N=m+5\ge11$, the logarithm of
$m^2(m^2-1)M_{q,4}/4096$ is strictly less than
\begin{align*}
 4\log(1-5/N)+\frac{N-8}{2}\log(1-8/N)
 &\le-4-\frac{8(N-10)}{(N-4)(2N-5)}\le-4.
\end{align*}
We used $\log(1-z)\le-2z/(2-z)$ for $0<z<1$; the derivative of
the difference of the two sides is
$-z^2/[(1-z)(2-z)^2]$. Thus the left side of
\eqref{eq:coefficient19} is less than $1024e^{-4}/m<19/m$.
The final comparison follows from
$e>163/60>19/7$ and $19^5>1024\cdot7^4$.

Multiplying \eqref{eq:I-four} by $K$ and using
\eqref{eq:coefficient19} and $m/[(m+3)(m+5)]<1/m$ gives
\[
 K I_B\le\frac{\theta}{m\delta^2}G(y),\qquad
 G(y)=\frac{y^2(459+304y+171y^2+38y^3)}{3(1+y)^4}.
\]
The identity
\[
 3(1+y)^4[24y-G(y)]
 =y[34y^4+117y^3+128y^2-171y+72]
\]
proves $G(y)\le24y$ for $y\ge0$. The only mixed-sign quadratic
$128y^2-171y+72$ is positive, since its discriminant is $-7623$.
Therefore
\begin{equation}\label{eq:KIB}
 K I_B\le\frac{12\theta d}{m\delta^3}.
\end{equation}
Substitution in \eqref{eq:raw-pre-W} gives exactly $\Fraw\le V$.
The comparison at $\alpha=0$ follows by continuity.

\section{Mathematical induction by affine transport}
\label{sec:induction}

The central sign statement is stronger than a stationary-point test.
\begin{lemma}[Certified transport inequality]\label{lem:transport}
Throughout the physical domain $\Omega$,
\begin{equation}\label{eq:transport}
 \boxed{\displaystyle
 mV_m+(\alpha+2/5)V_\alpha<0.}
\end{equation}
The hypothesis $Q\ge0$ is not needed in this lemma.
\end{lemma}
The complete algebraic certificate proving this lemma appears in
Section~\ref{sec:certificate}. We first show how it resolves the
maximum problem, including moving boundaries and changes of maximizer.

Fix $6\le m_1<m_2$ and choose any maximizer $\alpha_2\in\mathcal A_{m_2}$.
Write $b=2/5$ and define the clipped affine path
\begin{equation}\label{eq:path}
 a(s)=\max\left\{0,\frac{\alpha_2+b}{m_2}s-b\right\},
 \qquad m_1\le s\le m_2.
\end{equation}
It obeys $0\le a(s)\le\alpha_2\le17$. Wherever $a(s)>0$,
\begin{equation}\label{eq:physical-path}
 s-2a(s)
 =\frac{s}{m_2}(m_2-2\alpha_2)
  +2b\left(1-\frac{s}{m_2}\right)>0.
\end{equation}
On its zero branch the same physical constraint is immediate. Thus
$V(s,a(s))$ is defined along the entire path, even before feasibility
has been checked.

On the positive branch, $a'(s)=(a(s)+b)/s$, so Lemma~\ref{lem:transport}
gives
\begin{equation}\label{eq:path-derivative}
 \frac{d}{ds}V(s,a(s))
 =\frac1s\{sV_m+(a(s)+b)V_\alpha\}<0.
\end{equation}
On the zero branch, \eqref{eq:V0} gives
\begin{equation}\label{eq:zero-derivative}
 \frac{d}{ds}V(s,0)
 =-\frac{31}{12s^2}-\frac1{4(s-2)^2}<0.
\end{equation}
The two branches meet continuously and have at most one corner.
It follows that $s\mapsto V(s,a(s))$ is strictly decreasing.

It remains to justify that the backward path stays in the geometric
feasible region. Since zero is feasible, its terminal value satisfies
\[
 V(m_2,\alpha_2)=M_V(m_2)\ge V(m_2,0)>\frac14.
\]
All earlier path values are therefore also greater than $1/4$.
At any positive physical point with $Q\le0$, however, $\theta\le0$,
and every $\theta$ term in \eqref{eq:V} is nonpositive. Hence
\begin{equation}\label{eq:infeasible-gap}
 V(s,\alpha)\le\frac r4+\frac1{2s}
 \le\frac1{12}+\frac1{12}=\frac16.
\end{equation}
This contradicts the path value. Thus $Q(s,a(s))>0$ wherever
$a(s)>0$; the zero branch is feasible by definition. In particular,
$a(m_1)\in\mathcal A_{m_1}$. We obtain
\[
 M_V(m_1)\ge V(m_1,a(m_1))
 >V(m_2,\alpha_2)=M_V(m_2),
\]
which proves \eqref{eq:max-descent}.

For the integer induction step, take $m_2=m$ and $m_1=m-1$
for any integer $m\ge7$. The exact comparison path is
\[
 a(s)+\frac25=\frac{s}{m}\left(\alpha_m+\frac25\right)
\]
until it reaches zero, after which it follows the origin. This proves
$M_V(m)<M_V(m-1)$. The argument does not assume that actual maximizers
are affine functions of $m$.

At an interior stationary point, \eqref{eq:transport} also gives the
particularly simple implication
\begin{equation}\label{eq:stationary-implication}
 V_\alpha=0\quad\Longrightarrow\quad V_m<0.
\end{equation}
No second-derivative condition is needed: the implication holds at
every interior stationary point, not only at local maxima.

\paragraph{The induction hypothesis.}
For an integer $m\ge6$, let $\mathcal P(m)$ denote the statement
$M_V(m)<4/5$. Section~\ref{sec:base} establishes $\mathcal P(6)$.
For each integer $m\ge7$, the backward comparison just proved gives
$M_V(m)<M_V(m-1)$. If $\mathcal P(m-1)$ holds, then
$M_V(m)<M_V(m-1)<4/5$, which is $\mathcal P(m)$.
Mathematical induction proves the scalar bound at all integer
degrees; the same comparison proves the stronger real-parameter
result. Section~\ref{sec:polynomial-bridge} then converts the
scalar bound into Sendov's conclusion.

\section{An elementary base estimate below four fifths}
\label{sec:base}

We prove $M_V(6)<4/5$ without a large coefficient certificate. Suppose
first that $\alpha>0$ is feasible, and put $h=\alpha+3$ and
$d=1-\alpha/3$. Identity~\eqref{eq:Q-identity} and $\eta\le\alpha/h$
give
\[
 \frac\alpha6-\frac\eta2
 \ge\frac\alpha6-\frac\alpha{2h}=\frac{\alpha^2}{6h},
 \qquad
 Q\le\frac\alpha h-\frac{\alpha^4}{36h^2d}.
\]
Since $Q\ge0$ and $\delta\ge3/h$,
\begin{equation}\label{eq:base-correction}
 \frac{Qd}{\alpha\delta^3}
 \le\frac{Qdh^3}{27\alpha}
 \le\frac{h^2d}{27}-\frac{\alpha^3h}{972}.
\end{equation}
The other terms of $V(6,\alpha)$ satisfy
\[
 \frac{\theta}{2(1-Q)}+\frac r4+\frac1{12}+\frac\theta{24}
 \le\frac14+\frac7{24h},\qquad
 \frac{3\theta}{16(1-Q)^2}\le\frac h{48}.
\]
Consequently
\begin{equation}\label{eq:base-T}
 V(6,\alpha)\le T(\alpha):=
 \frac14+\frac7{24h}+\frac h{48}
 +\frac{h^2(3-\alpha)}{81}-\frac{\alpha^3h}{972}.
\end{equation}
Collecting terms yields
\begin{equation}\label{eq:quintic-gap}
 \frac45-T(\alpha)=\frac{P_5(\alpha)}{19440(\alpha+3)},
\end{equation}
where
\[
 P_5(\alpha)=20\alpha^5+360\alpha^4+1620\alpha^3
             -405\alpha^2-4698\alpha+3321.
\]
For $\alpha=1+x\ge1$, its positivity is immediate from
\begin{equation}\label{eq:base-positive-shift}
 P_5(1+x)=20x^5+460x^4+3260x^3+6815x^2+892x+218>0.
\end{equation}
For $0\le\alpha\le1$, put $t=1-\alpha\in[0,1]$. Then
\begin{align}\label{eq:base-positive-unit}
 P_5(1-t)={}&(50t-9)^2+1055t^2+8t+137+440t^4\notag\\
 &+3260t^2(1-t)+20t^4(1-t)>0.
\end{align}
Every term on the right is nonnegative, and the constant is positive.
Finally $V(6,0)=107/144<4/5$. Continuity and compactness of the feasible
slice now imply $M_V(6)<4/5$. Together with Section~\ref{sec:induction},
this proves $V(m,\alpha)<4/5$ for all the stated parameters.

The negative correction retained in \eqref{eq:base-correction} is useful:
it preserves the loss caused by the geometric mismatch
$\alpha/m-\eta/2$. The remaining estimates need only $\eta\le\alpha/(\alpha+3)$.

\section{The exact transport certificate}
\label{sec:certificate}

We now prove Lemma~\ref{lem:transport}. The reduction below is explicit;
the final polynomial positivity check is supplied as a finite exact
certificate, not as a numerical grid or a fitted inequality.

\subsection{Coordinates and the cleared numerator}

Retain $u$ from \eqref{eq:defs-envelope} and put
\[
 v=1-u,\quad t=\frac6{mv},\quad W=30-u^2+30t,\quad C=60-uW,
\]
\[
 \Delta=30-30u+u^3,\quad d=1-ut,\quad
 \ell=3-vt,\quad J=120(30-u^2)-uW^2,\quad H=v^2tJ.
\]
The variable $t$ here is a new coordinate, unrelated to the integration
variable of Section~\ref{sec:majorization}. Direct substitution gives
\[
 c=C/60,\quad \delta=\Delta/30,\quad
 \theta=\frac{vJ}{10800d},\quad \frac1m=\frac{vt}{6},\quad
 m-2=\frac{2\ell}{vt}.
\]
In these coordinates the rational majorant has five terms:
\begin{equation}\label{eq:five-terms}
 V=\frac{vJ}{6C^2}+\frac{vW}{360}
 +\frac{H}{259200d}+\frac{450dH}{C^4\ell}
 +\frac{5H}{2\Delta^3}.
\end{equation}
Define $L=(2+13u)\partial_u-13t\partial_t$. The transport operator is
\begin{equation}\label{eq:operator}
 \Dp:=m\partial_m+(\alpha+2/5)\partial_\alpha=\frac v{15}L.
\end{equation}
Let the integer polynomial $P(u,t)$ be defined by the following
product-rule expression:
\begin{align}\label{eq:poly-def}
 P={}&-43200[C\,L(vJ)-2vJ\,LC]C^2\ell^2d^2\Delta^4\notag\\
 &-720L(vW)C^5\ell^2d^2\Delta^4\notag\\
 &-[d\,LH-H\,Ld]C^5\ell^2\Delta^4\notag\\
 &-116640000[C\ell\,L(dH)-dH(4\ell\,LC+C\,L\ell)]d^2\Delta^4\notag\\
 &-648000[\Delta\,LH-3H\,L\Delta]C^5\ell^2d^2.
\end{align}
The quotient rule applied to \eqref{eq:five-terms} proves the identity
\begin{equation}\label{eq:positive-denominator}
 \boxed{\displaystyle
 -\Dp V=\frac{vP(u,t)}{3888000C^5\ell^2d^2\Delta^4}.}
\end{equation}
The denominator and $v$ are positive on $\Omega$:
$v\ge3/20$, $d>0$, $\Delta=30\delta>0$,
$C=30(d+\delta)>0$, and $\ell=3-6/m\ge2$.
It remains to prove $P>0$.

\subsection{Seven rectangles and Bernstein positivity}

The polynomial $P$ has bidegree $(37,12)$ and 374 nonzero terms.
The physical conditions imply
\[
 0\le u\le17/20,\qquad ut<1,\qquad vt\le1.
\]
For $0\le u\le1/2$ put $z=vt=6/m$ and define
\[
 P_{\rm lo}(u,z)=v^{12}P(u,z/v).
\]
For $1/2\le u\le17/20$ put $z=ut=2\alpha/m$ and define
\[
 P_{\rm hi}(u,z)=u^{12}P(u,z/u).
\]
Both are integer polynomials of bidegree $(45,12)$; the positive
factors do not change their signs. The seven rectangles in
Table~\ref{tab:certificate} cover these transformed domains.

On any rectangle $[u_0,u_1]\times[z_0,z_1]$, substitute
$u=u_0+(u_1-u_0)x$, $z=z_0+(z_1-z_0)y$. If the resulting power
expansion is $\sum a_{kl}x^ky^l$, its tensor Bernstein coefficients
of bidegree $(45,12)$ are exactly
\begin{equation}\label{eq:bernstein}
 \beta_{ij}=\sum_{k\le i,\,l\le j}
 a_{kl}\frac{\binom{i}{k}}{\binom{45}{k}}
        \frac{\binom{j}{l}}{\binom{12}{l}},\qquad
 0\le i\le45,\ 0\le j\le12.
\end{equation}
The polynomial equals
\[
 \sum_{i=0}^{45}\sum_{j=0}^{12}\beta_{ij}
 \binom{45}{i}x^i(1-x)^{45-i}
 \binom{12}{j}y^j(1-y)^{12-j}.
\]
These basis functions are nonnegative and sum to one. Positivity
of all coefficients therefore proves positivity throughout a rectangle.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Polynomial & $u$ interval & $z$ interval & Bound on every $\beta_{ij}$\\
\midrule
$P_{\rm lo}$ & $[0,1/2]$ & $[0,1/2]$ & $>10^{14}$\\
$P_{\rm lo}$ & $[0,1/2]$ & $[1/2,1]$ & $>10^{10}$\\
$P_{\rm hi}$ & $[1/2,17/20]$ & $[0,1/2]$ & $>10^{13}$\\
$P_{\rm hi}$ & $[1/2,17/20]$ & $[1/2,3/4]$ & $>10^{13}$\\
$P_{\rm hi}$ & $[1/2,17/20]$ & $[3/4,7/8]$ & $>10^{11}$\\
$P_{\rm hi}$ & $[1/2,17/20]$ & $[7/8,15/16]$ & $>10^{10}$\\
$P_{\rm hi}$ & $[1/2,17/20]$ & $[15/16,1]$ & $>10^6$\\
\bottomrule
\end{tabular}
\caption{Exact conservative lower bounds for the unscaled rational
Bernstein coefficients. Each row contains $46\cdot13=598$
coefficients, giving $4186$ positive coefficients in total.}
\label{tab:certificate}
\end{table}

The versioned computational supplement~\cite{ancompanion2026}
contains \texttt{transport\_certificate.json}, which records every
coefficient as a positive integer times a common positive rational
scale for its cell, together with the expanded $P$.
The accompanying \texttt{verify\_transport\_certificate.py} reconstructs
$P$ from \eqref{eq:poly-def} using integer polynomial arithmetic,
performs the two substitutions, computes the coefficients as exact
fractions, and compares all of them with the saved certificate.
It verifies the seven positivity statements in Table~\ref{tab:certificate}.
Thus $P_{\rm lo},P_{\rm hi}>0$ on their rectangles and $P>0$ throughout
the physical domain. Identity~\eqref{eq:positive-denominator} proves
Lemma~\ref{lem:transport}.

\paragraph{Verification status.}
Running \texttt{python verification/verify\_transport\_certificate.py}
from the supplement's root directory requires only
the Python standard library. It uses exact integers and rational
numbers; there is no floating-point arithmetic, quadrature, numerical
differentiation, optimization, or external computer algebra system.
Its conclusion is an exact finite positivity proof. Nevertheless,
checking 4186 signs in this form is computer assistance. A short
manual proof of the transport lemma would require an additional
simplification, such as a small collection of positive decompositions.
No such simplification is claimed here. The exact file versions,
checksums, and verification modes are specified in
Section~\ref{sec:reproducibility}.

\section{Consequences, geometry, and reproducibility}\label{sec:discussion}
\label{sec:limit}\subsection{The common limiting height}

The envelope satisfies $\eta\le\alpha/(\alpha+3)$, and therefore
\[
 \frac{r}{1-\eta}
 =\frac{\eta}{\alpha(1-\eta)}\le\frac13,
\]
with the continuous value at $\alpha=0$. The first two terms of
\eqref{eq:V} consequently satisfy, on the feasible domain,
\[
 \frac{\theta}{2(1-Q)}+\frac r4
 \le\frac{r}{2(1-\eta)}+\frac r4
 \le\frac16+\frac1{12}=\frac14.
\]
The remaining terms tend uniformly to zero: throughout the fixed cap,
$\theta\le r\le1/3$, $d\le1$, and
$1-Q\ge\delta\ge3/(\alpha+3)\ge3/20$.
Together with $M_V(m)\ge V(m,0)>1/4$ and \eqref{eq:V0}, this proves
$M_V(m)\to1/4$. The inequalities
\[
 \Fraw(m,0)\le M_{\rm raw}(m)\le M_V(m)
\]
and \eqref{eq:raw-origin} give the same limit for $M_{\rm raw}$.
This completes Theorem~\ref{thm:main}.

\subsection{What the affine geometry contributes}

In the coordinates $x=\log m$ and $y=\log(\alpha+2/5)$, the
transport operator is $\partial_x+\partial_y$. Its trajectories
are lines of constant $(\alpha+2/5)/m$. The proof shows that $V$
decreases along every such trajectory in the physical region.
The origin has value above $1/4$, whereas every positive physical
point with $Q\le0$ has value at most $1/6$. This separation keeps
a backward trajectory from a maximizer inside the feasible region.
The maximum comparison consequently survives changes in the
optimizing branch.

The paths belong to the scalar parameter domain. We do not construct
a polynomial at degree $n-1$ by modifying a given polynomial at
degree $n$, and an arbitrary feasible scalar pair need not be
realizable by a polynomial. The polynomial application uses only
the forward implication proved in Section~\ref{sec:polynomial-bridge}:
a counterexample would produce an admissible pair with raw value
at least one. The scalar induction excludes all such pairs.

The exact affine comparison law should also be distinguished from
an affine formula for the optimizer. The latter changes branches
and can reach the cap or the origin. Likewise, the present maximum
descent theorem does not require joint concavity of $V$ in $m$ and
$\alpha$. It uses a controlled directional derivative instead.

\subsection{Relation to the preceding proofs}

The earlier scalar optimization proof~\cite{anv1} controls the
unbounded degree parameter by monotonicity and log-concavity of
separate upper terms. The September distillation~\cite{anhand2026}
gives a hand-checkable verification within that approach. The
geometric manuscript~\cite{angeometry2026} studies curvature and
maximizers of a refined scalar profile and develops a complementary
analytic completion, informed by Zhang's weighted-kernel estimates
\cite{zhang2026}.

Here the geometric defect $Q$ is retained while the integral is
relaxed. The resulting rational function supports a global affine
degree comparison. The elementary base case and one transport
inequality replace the need to track all optimizing branches over
the degree range. The price is that the current proof of the
transport sign uses a substantial exact coefficient certificate.
Thus the contribution is the induction mechanism and its geometric
explanation, rather than a claim of a shorter unaided verification
than the existing analytic proofs.

The bound $4/5$ is a ceiling for an auxiliary scalar obstruction.
It supplies room for analytic relaxations but is not a replacement
for the sharp critical-distance constant one in Sendov's theorem.
The family $z^n-1$ already shows why a uniform smaller distance
constant cannot hold without additional hypotheses.

\subsection{Reproducibility and the remaining simplification question}
\label{sec:reproducibility}

The mathematical certificate is specified by the factored polynomial
definition, the two domain substitutions, the seven rational
rectangles, and the Bernstein coefficient formula in
Section~\ref{sec:certificate}. The accompanying computational
supplement~\cite{ancompanion2026}, version~\CompanionVersion,
contains \texttt{verify\_transport\_certificate.py} and
\texttt{transport\_certificate.json}. The verifier reconstructs
the numerator from the displayed differentiation formula and checks
all coefficients using exact integer and rational arithmetic. It
requires only the Python standard library and was checked with
CPython~3.12.14.
\begin{samepage}
From the supplement's root directory, run
\begin{quote}\small\ttfamily
python verification/verify\_transport\_certificate.py
\end{quote}
\end{samepage}
A successful run confirms exact agreement with the saved certificate,
seven cells, all 4186 positive coefficients, and the seven displayed
lower bounds. Essential conditions use explicit error checks, including
when Python optimization is enabled. The option \texttt{--write}
generates a certificate and reports generation separately from
verification. Numerical maximization is absent from this check.

The following SHA-256 digests identify the two proof files in
version~\CompanionVersion:
\begin{quote}\small
\texttt{verify\_transport\_certificate.py}\\
\texttt{\VerifierSHA}\\[3pt]
\texttt{transport\_certificate.json}\\
\texttt{\CertificateSHA}
\end{quote}
The supplement also contains \texttt{MANIFEST.json} and
\texttt{SHA256SUMS.txt}, which identify its complete file set,
the matching manuscript version, the interpreter version,
and the expected verification output.

The figure data and \texttt{reproduce\_figures.py} are supplied
separately in the same supplement. Their role is numerical
motivation and illustration. The script requires NumPy, SciPy,
and Matplotlib, and recomputes the two maxima independently when
requested. The paper's TeX and figure sources form a separate
manuscript package. The author's broader project is maintained at
\url{https://github.com/SJanPerth/Sendov-Proof-Distillation}.

A short fully hand-checkable induction proof would replace the
4186 coefficient signs by a small collection of transparent
positive decompositions. This is now a precisely isolated problem:
the comparison argument, base case, and polynomial-to-scalar
connection do not depend on how the transport sign is proved.
Appendix~\ref{sec:tail} already gives an elementary pointwise
degree derivative for $m\ge64$.

\paragraph{Acknowledgments and use of AI.}
The polynomial reduction is due to Mazur and Tao, and the weighted
kernel method was informed by Zhang's recent work. This manuscript
was developed with substantial assistance from OpenAI ChatGPT,
including mathematical exploration, symbolic manipulation,
numerical experiments, exact-certificate construction, and drafting.
The role of computation and the distinction between numerical
evidence and exact certification are stated explicitly above.

\appendix
\section{The analytic cubic polar envelope}
\label{sec:verified-envelope}

This section reproduces the cubic-envelope argument from the
geometric manuscript~\cite{angeometry2026}. We use the polar inequality
and the cap $0<\alpha\le17$ supplied by
Appendix~\ref{app:reduction-complete}; the hyperbolic comparison and
the cubic envelope are proved below.

\subsection{A short hyperbolic comparison}

\begin{lemma}\label{lem:short-hyperbolic}
For $0<x\le10$,
\[
 \coth x-\frac1x<
 \frac{x}{\sqrt{9+8x^2/7}}.
\]
Consequently, for $0\le x\le10$,
\[
 \log\frac{\sinh x}{x}\le
 \frac78\left(\sqrt{9+\frac87x^2}-3\right),
\]
where the quotient at zero is interpreted continuously, and the inequality
is strict for $x>0$.
\end{lemma}

\begin{proof}
Put
\[
 h(x)=\coth x-\frac1x,\qquad
 v(x)=\frac{x}{\sqrt{9+8x^2/7}},\qquad
 w(x)=\sqrt{9+8x^2/7},\qquad D=h-v.
\]
The identities
\[
 h'=1-h^2-\frac{2h}{x},\qquad v'=\frac9{w^3}
\]
give
\begin{equation}\label{eq:riccati-comparison}
 D'+\left(h+v+\frac2x\right)D
 =\frac{(w-3)(w^2-13w+24)}{8w^3}=:R(x).
\end{equation}
For $x>0$ we have $w>3$.  The smaller root of
$w^2-13w+24$ is $(13-\sqrt{73})/2<3$, and the larger root
is $(13+\sqrt{73})/2>3$.  Thus $R$ changes sign exactly once
from negative to positive as $x$ increases over $(0,\infty)$.

Put
\[
 G(x)=\frac78\left(\sqrt{9+\frac87x^2}-3\right),\qquad
 \mu(x)=x\sinh x\,e^{G(x)}.
\]
Since $G'=v$, we have $\mu'/\mu=h+v+2/x$ for $x>0$.
Thus $W:=\mu D$ satisfies $W'=\mu R$ and decreases and then
increases.  Moreover,
\[
 W(x)=e^{G(x)}
 \left(x\cosh x-\sinh x-\frac{x^2\sinh x}{w(x)}\right)
\]
extends continuously to $W(0)=0$.

At the other endpoint,
\[
 e^{20}>\sum_{k=0}^{4}\frac{20^k}{k!}=8221>4001,
\]
and hence
\[
 h(10)=\frac9{10}+\frac2{e^{20}-1}
 <\frac{1801}{2000}.
\]
On the other hand,
\[
 v(10)^2=\frac{700}{863}>
 \left(\frac{1801}{2000}\right)^2,
\]
because
$700\cdot2000^2-863\cdot1801^2=772337>0$.
Therefore $D(10)<0$.

It follows that $W(10)<0$.  Because $W'$ is initially strictly
negative and changes sign at most once, from negative to positive,
the endpoint values $W(0)=0$ and $W(10)<0$ imply $W(x)<0$ for
every $0<x\le10$.  Since $\mu(x)>0$ there, $D(x)<0$ follows.
Finally,
\[
 \frac{d}{dx}\log\frac{\sinh x}{x}=h(x),\qquad
 \int_0^x v(s)\,ds
 =\frac78\left(\sqrt{9+\frac87x^2}-3\right).
\]
Both primitives vanish at zero, which proves the stated integral bound
and its strictness for positive $x$.
\end{proof}

\subsection{The cubic polar envelope}

\begin{theorem}\label{thm:verified-cubic-envelope}
Let $0<\alpha\le17$, and suppose
\[
 I(\alpha,\eta)
 :=\int_0^1
    \exp\bigl(\alpha[-1+(2-\eta)t]\bigr)\,dt>1.
\]
Then
\[
 \eta<\eta_{\mathrm c}(\alpha)
 :=u-\frac{u^3}{30},\qquad
 u=\frac{\alpha}{\alpha+3}.
\]
In particular, this applies to every positive polar parameter permitted
by the stated reduction.
\end{theorem}

\begin{proof}
For fixed $\alpha>0$,
\[
 I_\eta=-\alpha\int_0^1t
           e^{\alpha[-1+(2-\eta)t]}\,dt<0,
\]
and $I(\alpha,1)=(1-e^{-\alpha})/\alpha<1$.
Thus $I>1$ implies $\eta<1$.
Suppose, towards a contradiction, that
$\eta\ge\eta_{\mathrm c}(\alpha)>0$.  Define
\[
 p=\frac{\alpha\eta}{2},\qquad
 x=\alpha-p=\alpha\left(1-\frac{\eta}{2}\right)>0.
\]
The polar integral has the exact form
\[
 I(\alpha,\eta)=e^{-p}\frac{\sinh x}{x};
\]
therefore $p<\log(\sinh x/x)$.

We first verify the range required by Lemma~\ref{lem:short-hyperbolic}.
Put $\psi(\alpha)=\alpha(1-\eta_{\mathrm c}(\alpha)/2)$.
Since $u'=(1-u)^2/3$ and
$\eta_{\mathrm c}'=(1-u^2/10)u'$, direct substitution gives
\[
 2\psi'(\alpha)-1
 =(1-u)^2+\frac{u^3(4-3u)}{30}>0.
\]
Hence $\psi$ is increasing, and under the contradiction hypothesis
\[
 0<x\le\psi(\alpha)\le\psi(17)
 =\frac{4775521}{480000}<10.
\]
The hyperbolic estimate now yields
\[
 p<\frac78
       \left(\sqrt{9+\frac87(\alpha-p)^2}-3\right).
\]
Both sides of the equivalent inequality
$3+8p/7<\sqrt{9+8(\alpha-p)^2/7}$ are positive.
Squaring and simplifying gives
\[
 Q_\alpha(p):=\frac{p^2}{7}+2(\alpha+3)p-\alpha^2<0.
\]
But $Q_\alpha$ is strictly increasing for $p\ge0$, and
$p\ge p_0:=\alpha\eta_{\mathrm c}(\alpha)/2$.  At this point,
\[
 \frac{Q_\alpha(p_0)}{\alpha^2}
 =\frac{u^2(u^4-60u^2+60)}{25200}>0.
\]
Indeed,
\[
 u^4-60u^2+60
 =1+(1-u^2)(59-u^2)>1
 \qquad(0<u<1).
\]
This contradicts $Q_\alpha(p)<0$ and proves the envelope.
\end{proof}

\section{The polynomial reduction and the cap on \texorpdfstring{$\alpha$}{alpha}}
\label{app:reduction-complete}

This section supplies the polynomial reduction used in the scalar proof.
The source is Tao~\cite[Lemma~6 and Propositions~10--11]{tao2026}
(accessed 30 November 2026). The notation below is reconciled directly with
equations (11)--(21) of that source. We give all needed deductions in full and
replace the decimal calculation in its bound on $\alpha$ by explicit
rational comparisons. The product polynomial below is called $G$, to avoid
confusing it with the scalar profile $F$ used elsewhere in this manuscript.

\subsection{Normalization and exact identities}

Let $p$ have degree $n$, all zeros in the closed unit disk, and an
interior distinguished zero whose distances from every critical point are
at least one. Rotate the zero to $a\in[0,1)$ and make $p$ monic.
Its other zeros are $z_1,\ldots,z_m$, where $m=n-1$, and the critical
points $\xi_1,\ldots,\xi_m$ satisfy $|a-\xi_j|\ge1$.
All that is used below is $a<1$ and $|z_j|\le1$; the other zeros need
not lie strictly inside the disk. The distinguished zero is simple,
since a multiple zero would itself be a critical point.

This setting also follows from a strict counterexample to Sendov's
non-strict conclusion: if its least critical distance is $d>1$, scaling
by $1/d$ makes the distinguished zero interior and all its critical
distances at least one. It therefore suffices for the non-strict conclusion of
Corollary~\ref{cor:sendov}.

The case $a=0$ is impossible. Indeed, evaluating the derivative of
$p(z)=z\prod_{j=1}^m(z-z_j)$ at zero gives
\[
 \prod_{j=1}^m(-z_j)=n\prod_{j=1}^m(-\xi_j).
\]
The modulus on the left is at most one, whereas that on the right is at
least $n$. Hence assume $0<a<1$ and put
\[
 q_j=\frac1{a-\xi_j},\qquad
 \mu=x+iy=\frac1m\sum_{j=1}^m q_j,
 \qquad
 G(t)=\prod_{j=1}^m(1-atq_j),\qquad
 W=\prod_{j=1}^m z_jq_j.
\]
Then $0<|q_j|\le1$, $|z_j|\le1$, $|\mu|\le1$, and $|W|\le1$.
The following four identities are exact:
\begin{align}
 \frac{a+\sum_jz_j}{n}
 &=a-\frac1m\sum_j\frac1{q_j},
 \label{eq:red-centroid}\\
 \prod_{j=1}^m\frac{1-az_j}{a-z_j}
 &=\int_0^1\prod_{j=1}^m\bigl(a+t(1-a^2)q_j\bigr)\,dt,
 \label{eq:red-polar-identity}\\
 \int_0^1G(t)\,dt&=\frac{(-1)^mW}{n},
 \label{eq:red-origin1}\\
 G(1)&=\frac{(-1)^m}{n}
 \left(W+aW\sum_{j=1}^m\frac1{z_j}\right).
 \label{eq:red-origin2}
\end{align}
Whenever a $z_j$ vanishes, $W/z_j$ means the product after cancellation;
thus the last identity is polynomial and has no singularity.

For completeness, the factorizations
\[
 p(z)=(z-a)\prod_j(z-z_j),\qquad
 p'(z)=n\prod_j\left(z-a+\frac1{q_j}\right)
\]
give the centroid identity by comparing the coefficients of $z^{n-2}$ in
$p'$. Since $p(a)=0$, integration on the line segment from $a$ to $z$ gives
\[
 p(z)=(z-a)\int_0^1 n\prod_j\left(t(z-a)+\frac1{q_j}\right)\,dt.
\]
Comparing its value at $z=1/a$ with the zero factorization, and dividing by
$p'(a)(1/a-a)$, gives the polar identity after multiplying by $a^m$.
Comparing the values at zero gives \eqref{eq:red-origin1}; evaluating $p'(0)$
in the two factorizations gives \eqref{eq:red-origin2}. These arguments
also prove the identities when zeros other than $a$ are repeated.

\subsection{The polar constraint}

Define
\[
 \alpha=\frac m2(1-a^2),\qquad
 \eta=1-2ax+a^2,
 \qquad \beta(t)=1-2axt+a^2t^2.
\]
Thus $0<\alpha<m/2$ and
\begin{equation}
 \beta(t)=(1-t)^2+\eta t+\frac{2\alpha}{m}t(1-t).
 \label{eq:red-kernel}
\end{equation}
Moreover,
\[
 \eta=(1-a)^2+2a(1-x)>0,
 \qquad
 \eta=1-x^2+(x-a)^2,
\]
and $\beta(t)>0$ for $0\le t\le1$.

For $|z|\le1$,
\[
 |1-az|^2-|a-z|^2=(1-a^2)(1-|z|^2)\ge0.
\]
Consequently the modulus of the left side of
\eqref{eq:red-polar-identity} is at least one. By the triangle inequality,
AM--GM applied to the squared moduli, and $|q_j|\le1$, this implies
\begin{align}
 1&\le\int_0^1\prod_j|a+t(1-a^2)q_j|\,dt\nonumber\\
 &\le\int_0^1
 \left(a^2+2atx(1-a^2)+t^2(1-a^2)^2\right)^{m/2}\,dt.
 \label{eq:red-raw-polar}
\end{align}
Put $\gamma=1-a^2>0$. The quadratic inside the last integral is at most
\[
 1+\gamma\{-1+(2-\eta)t\},
\]
because the difference is $\gamma^2t(1-t)$. Both the original quadratic and its
affine majorant are nonnegative. Since $1+s\le e^s$ and $m\gamma/2=\alpha$, integration gives the
strict inequality
\begin{equation}
 1<I(\alpha,\eta):=
 \int_0^1e^{\alpha[-1+(2-\eta)t]}\,dt.
 \label{eq:red-polar}
\end{equation}
Strictness follows, for example, from $\gamma^2t(1-t)>0$ for $0<t<1$.
If $\eta\ge1$, the exponential integrand is at most one throughout the
interval and strictly smaller on an interval of positive length. Therefore
$0<\eta<1$. Evaluating the integral yields
\[
 I(\alpha,\eta)=
 \frac{e^{\alpha(1-\eta)}-e^{-\alpha}}{\alpha(2-\eta)}.
\]
It follows that $e^{\alpha(1-\eta)}>\alpha$ and hence
\begin{equation}
 1-\eta>\frac{\log\alpha}{\alpha}.
 \label{eq:red-log-bound}
\end{equation}
Also $1-\eta=2a(x-a/2)>0$, so $x>a/2>0$.

\subsection{Two elementary product estimates}

We give elementary proofs of the two product estimates used to control
the origin identities; neither requires a separate imported theorem.

First, for $m\ge3$ and nonnegative $v_1,\ldots,v_m$,
\begin{equation}
 \frac1m\sum_{j=1}^m\prod_{k\ne j}v_k
 \le\left(\frac1m\sum_{j=1}^m v_j\right)^{m-1}
 \le\left(\frac1m\sum_{j=1}^m v_j^2\right)^{(m-1)/2}.
 \label{eq:red-maclaurin}
\end{equation}
The second inequality is Cauchy--Schwarz. For the first, fix the sum of
the $v_j$. On the resulting compact simplex choose a maximizer of the
elementary symmetric polynomial $e_{m-1}$ that minimizes $\sum_jv_j^2$.
If two entries $v_i,v_j$ are unequal, replacing them by their average
cannot decrease $e_{m-1}$: the terms involving both entries have the form
$v_iv_j e_{m-3}(\text{other entries})$, and the terms involving just one
depend only on $v_i+v_j$. The coefficient $e_{m-3}$ is nonnegative.
The averaging strictly decreases $\sum_jv_j^2$, a contradiction. The
maximizer therefore has all entries equal, which proves the first bound.

Second, for points $w_1,\ldots,w_N$ in the closed unit disk,
\begin{equation}
 \left(\prod_j|w_j|\right)
 \sum_j\left|\frac1{w_j}-\overline{w_j}\right|
 \le1-\prod_j|w_j|^2.
 \label{eq:red-defect}
\end{equation}
The expression on the left is interpreted after cancellation at zero.
Writing $r_j=|w_j|$, it equals
$D_N=\sum_j(1-r_j^2)\prod_{k\ne j}r_k$.
If $P=\prod_{j<N}r_j$ and $r=r_N$, induction gives
\[
 D_N\le r(1-P^2)+P(1-r^2)\le1-P^2r^2,
\]
because the difference in the last comparison is
$(1-P)(1-r)(1-Pr)\ge0$. This argument includes zero radii directly.

\subsection{The raw origin inequality}

Assume $n\ge5$, equivalently $m\ge4$. Differentiating $G$ gives the exact
identity
\[
 G'(t)=-ma\mu G(t)
       -a^2t\sum_{j=1}^m q_j^2\prod_{k\ne j}(1-atq_k).
\]
Since
\[
 \frac1m\sum_j|1-atq_j|^2
 =1-2axt+\frac{a^2t^2}{m}\sum_j|q_j|^2\le\beta(t),
\]
\eqref{eq:red-maclaurin} implies
\[
 |G'(t)+ma\mu G(t)|\le a^2mt\,\beta(t)^{(m-1)/2}.
\]
Integrating, using $G(0)=1$, and applying the triangle inequality gives
\begin{equation}
 1\le\left|G(1)+ma\mu\int_0^1G(t)\,dt\right|
       +a^2m\int_0^1t\beta(t)^{(m-1)/2}\,dt.
 \label{eq:red-integrated-origin}
\end{equation}

Conjugating the centroid identity and multiplying by $W$ yields
\[
 W\sum_j\left(\frac mn\overline{z_j}
                       +\frac1{\overline{q_j}}\right)
 =\frac{am^2W}{n}.
\]
Apply \eqref{eq:red-defect} to the $2m$ points
$z_1,\ldots,z_m,\overline{q_1},\ldots,\overline{q_m}$.
Since $m/n\le1$, replacing the conjugate terms by reciprocals, and vice
versa, gives an error $\Delta$ satisfying
\[
 W\left(\frac mn\sum_j\frac1{z_j}+m\mu-\frac{am^2}{n}\right)
 =\Delta,\qquad |\Delta|\le1-|W|^2.
\]
In particular,
\[
 W\sum_j\frac1{z_j}=maW-n\mu W+\frac nm\Delta.
\]
Substitution in \eqref{eq:red-origin1}--\eqref{eq:red-origin2} gives
\[
 \left|G(1)+ma\mu\int_0^1G(t)\,dt\right|
 \le\rho D+\frac am(1-\rho^2),
 \qquad
 \rho=|W|,\quad D=\left|\frac{1+ma^2-a\mu}{n}\right|.
\]
We next show $D>2a/m$. Indeed,
\[
 D\ge\frac{1+ma^2-a}{n},
\]
and the required strict inequality reduces to
\[
 m^2a^2-(3m+2)a+m>0.
\]
Its leading coefficient is positive and its discriminant is negative:
\[
 4m^3-(3m+2)^2
 =60+(m-4)(4m^2+7m+16)>0\qquad(m\ge4).
\]
It follows that $\rho D+(a/m)(1-\rho^2)$ increases for $0\le\rho\le1$,
and hence is at most $D$.

The complex number inside $D$ has real part
$s=(1+ma^2-ax)/n>ma^2/n>0$ and imaginary part $-ay/n$.
Using $|s+it|\le s+t^2/(2s)$ and $y^2\le1-x^2$,
\[
 D\le\frac{1+ma^2-ax}{n}+\frac{1-x^2}{2mn}.
\]
Insert these estimates into \eqref{eq:red-integrated-origin}, multiply by
$n$, and use $m(1-a^2)=2\alpha$. We obtain
\begin{equation}
 \boxed{2\alpha+ax\le\frac{1-x^2}{2m}
 +a^2n m\int_0^1t\beta(t)^{(m-1)/2}\,dt.}
 \label{eq:red-raw-origin}
\end{equation}
This proves Proposition~11(i) in the notation of the scalar argument.

\subsection{An explicit rational proof that \texorpdfstring{$\alpha\le17$}{alpha<=17}}

Suppose for contradiction that $\alpha>17$. Since $\alpha<m/2$ and $m$
is an integer, $m\ge35$ and $n\ge36$. We already know $x>0$.
For $0\le t\le\min\{x/a,1\}$,
\[
 \beta(t)\le1-axt\le e^{-axt},
\]
whereas on the remaining interval, if present, $\beta(t)\le\eta$.
Consequently
\[
 \int_0^1t\beta(t)^{(m-1)/2}\,dt
 \le\frac4{(m-1)^2a^2x^2}+\frac12\eta^{(m-1)/2}.
\]
Dropping the positive term $ax$ from \eqref{eq:red-raw-origin} and using
$1-x^2\le1$ gives
\[
 2\alpha\le\frac1{2m}
 +\frac{4nm}{(m-1)^2x^2}
 +\frac{a^2nm}{2}\eta^{(m-1)/2}.
\]
Since $x^2\ge1-\eta$ and \eqref{eq:red-log-bound} holds,
\[
 \frac1{x^2}<\frac\alpha{\log\alpha},\qquad
 \eta\le e^{-(1-\eta)}<\alpha^{-1/\alpha}.
\]
Set $v=a^2/(1-a^2)>0$, so $m=2\alpha(1+v)$. Dividing the last origin
estimate by $\alpha$ and simplifying yields
\begin{equation}
 2\le\frac1{2m\alpha}
 +\frac{4nm}{(m-1)^2\log\alpha}
 +\frac{2n}{m}v(1+v)\alpha^{-v}\alpha^{1/(2\alpha)}.
 \label{eq:red-cap-prebound}
\end{equation}

We record three elementary numerical bounds, with exact certificates:
\begin{equation}
 \log17>\frac{14}{5},\qquad
 17^{1/34}<\frac{11}{10},\qquad
 \max_{v\ge0}v(1+v)e^{-14v/5}<\frac3{16}.
 \label{eq:red-cap-constants}
\end{equation}
For the first bound, the exponential series and a geometric tail give
\[
 e^{14/5}\le
 \sum_{k=0}^4\frac{(14/5)^k}{k!}
 +\frac{(14/5)^5}{5!\,[1-(14/5)/6]}
 =\frac{311791}{18750}<17.
\]
For the second, $e^3>\sum_{k=0}^5 3^k/k!=92/5>17$, hence
$\log17<3$. The geometric majorant of the exponential series gives
\[
 17^{1/34}<e^{3/34}\le\frac1{1-3/34}
 =\frac{34}{31}<\frac{11}{10}.
\]
For the third, the sign of the derivative of $v(1+v)e^{-14v/5}$ is the
sign of $\phi(v)=1-(4/5)v-(14/5)v^2$. This polynomial strictly decreases
on $[0,\infty)$ and has one zero $v_*$, with
\[
 \phi(47/100)=\frac{137}{25000}>0,
 \qquad
 \phi(473/1000)=-\frac{12103}{2500000}<0.
\]
The maximum occurs at $v_*$. Because
\[
 \frac{473}{1000}\frac{1473}{1000}<\frac{697}{1000},
 \qquad
 e^{329/250}>
 \sum_{k=0}^{5}\frac{(329/250)^k}{k!}>\frac{3719}{1000},
\]
we obtain
\[
 v_*(1+v_*)e^{-14v_*/5}<\frac{697}{3719}<\frac3{16};
\]
the last comparison is $11152<11157$. The intermediate finite-sum
comparison is also rational; its positive difference is
$75730383899/117187500000000$.

Finally, $nm/(m-1)^2=(m+1)m/(m-1)^2$ and $n/m$ decrease with $m$.
The function $\alpha^{1/(2\alpha)}$ decreases for $\alpha\ge17$,
and $\alpha^{-v}\le17^{-v}<e^{-14v/5}$. Applying
\eqref{eq:red-cap-constants} to \eqref{eq:red-cap-prebound} therefore gives
\[
 2<\frac1{2\cdot35\cdot17}
 +\frac{4\cdot36\cdot35}{34^2}\frac5{14}
 +\frac{72}{35}\frac3{16}\frac{11}{10}
 =\frac{401003}{202300}<2,
\]
a contradiction. Hence $\alpha\le17$. Replacing the first strict sign
by a non-strict sign would also suffice; the final rational gap is
$3597/202300$.

The conclusions needed in the main text are now all established:
an interior counterexample with $m\ge6$ supplies
$0<\alpha<m/2$, $\alpha\le17$, $0<\eta_0<1$, the polar inequality,
and the raw origin inequality \eqref{eq:red-raw-origin}.
Section~\ref{sec:polynomial-bridge} transfers this obstruction to
the cubic envelope and applies the rational degree induction.
No converse from arbitrary scalar pairs to polynomials is required.

\section{The continuous raw value at the origin}

At $\alpha=0$, $B(t)=(1-t)^2$ and
$J_p=1/[m(m+1)]$. The numerator of \eqref{eq:raw} vanishes.
The envelope has $\eta'(0)=1/3$, hence
\[
 c_\alpha(0)=-\frac1m-\frac16,\qquad
 d_\alpha(0)=-\frac2m,\qquad Q_\alpha(0)=\frac13.
\]
Differentiating the integral at zero gives two beta integrals:
\begin{align*}
 (J_p)_\alpha(m,0)
 &=p\int_0^1t^2(1-t)^{m-3}
       \left[\frac2m(1-t)+\frac13\right]dt\\
 &=\frac{2}{m^2(m+1)}+\frac{1}{3m(m-2)}.
\end{align*}
Differentiating the numerator of \eqref{eq:raw} and dividing by two
therefore yields
\[
 \Fraw(m,0)
 =\frac12\left[\frac1{6m}+\frac1m+\frac16
                   +\frac{m+1}{3(m-2)}\right]
 =\frac14+\frac7{12m}+\frac1{2(m-2)}.
\]
The differentiations are valid for $m\ge6$; the derivative integrand
has an integrable power at the endpoint. This also verifies continuity
of the raw profile on the compact feasible slice.

\section{An elementary pointwise tail from degree sixty-four}
\label{sec:tail}

There is a shorter derivative proof for sufficiently large degree.
For every $m\ge64$ and $0\le\alpha\le17$, the entire capped interval
is feasible and
\begin{equation}\label{eq:tail-conclusion}
 V_m(m,\alpha)<-\frac1{2m^2}.
\end{equation}
This assertion needs no polynomial coefficient certificate.

To prove it, put $z=1/m$ and retain $r=\eta/\alpha$ and
$\theta=Q/\alpha$ with their continuous origin values. The envelope
gives
\[
 r\ge\frac{29}{600},\qquad
 \eta\le\eta(17)=\frac{199087}{240000}<\frac56.
\]
Identity~\eqref{eq:theta-stable} implies
\[
 \theta d=r-\alpha(z+r/2)^2,
 \quad
 \frac{d}{dz}(z\theta d)
 =r\left(1-\frac\eta4-2\alpha z-\frac{3\alpha z^2}{r}\right).
\]
For $0\le z\le1/64$, the bracket is bounded below by
\[
 1-\frac5{24}-\frac{17}{32}-\frac{30600}{4096\cdot29}
 =\frac{125}{44544}>0.
\]
Since $z\theta d$ vanishes at $z=0$, this proves $\theta d>0$
for $0<z\le1/64$. Also
\[
 d=1-2\alpha z\ge1-\frac{34}{64}=\frac{15}{32}>0,
\]
so $\theta>0$, and hence feasibility holds at every positive $\alpha$.
Also $z\le1/64<29/1200\le r/2$, so
\[
 d-c=\alpha(r/2-z)\ge0,\quad
 \theta_z=\frac{2c(d-c)}{d^2}\ge0,\quad Q_z=\alpha\theta_z\ge0.
\]
Rewrite the majorant as
\[
 V=\frac{\theta}{2(1-Q)}+\frac r4+\frac z2+\frac{z\theta}{4}
   +\frac{3\theta z}{4(1-Q)^2(1-2z)}
   +\frac{6z\theta d}{\delta^3}.
\]
Every $z$-dependent term is nondecreasing, and the last is strictly
increasing. The explicit term $z/2$ therefore gives $V_z>1/2$.
As $\partial_m=-m^{-2}\partial_z$, this proves
\eqref{eq:tail-conclusion}. In particular, for $64\le m_1<m_2$,
\[
 M_V(m_2)<M_V(m_1)-\frac1{2m_1}+\frac1{2m_2}.
\]
This follows by integrating the pointwise inequality and evaluating
at a maximizing parameter for $m_2$.

\begingroup\small\raggedright

\endgroup
\end{document}